\documentclass[11pt, letterpaper, english]{amsart}
\usepackage{amsmath} % utilities for mathematics
\usepackage{amsthm} % utilities for theorem environment
\usepackage{amssymb} % loads mathematical fonts
\usepackage[dvipsnames]{xcolor}
\usepackage{amscd} % utilities for commutative diagrams
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage[boxed]{algorithm2e}
\usepackage{subcaption}% <-- added

\usepackage{array} % core package
\usepackage[cal=boondoxo,scr=euler]{mathalfa}
\usepackage[backref=page,linktocpage]{hyperref} % permits navigating on the pdf
\usepackage{cleveref} % smart referencing
\usepackage{caption} %
\usepackage{graphics,graphicx} % permits putting images
\usepackage{tikz,tikz-cd} % tool for diagrams

\usetikzlibrary{graphs,graphs.standard,calc}

\usetikzlibrary{decorations.pathreplacing,}%angles,quotes

\usepackage{enumerate} % permits enumerating using letters or other symbols

\DeclareMathAlphabet{\mathsf}{OT1}{\sfdefault}{m}{n}

\newcommand{\nocontentsline}[3]{}
\newcommand{\tocless}[2]{\bgroup\let\addcontentsline=\nocontentsline#1{#2}\egroup}

\hypersetup{
    colorlinks = true,
    linkbordercolor = {white},
    linkcolor = {NavyBlue},
    anchorcolor = {black},
    citecolor = {NavyBlue},
    filecolor = {cyan},
    menucolor = {NavyBlue},
    runcolor = {cyan},
    urlcolor = {NavyBlue}
}

\usepackage[margin=1.65in]{geometry} 
\usepackage{verbatim}

\usepackage{scalerel}

\newtheoremstyle{teoremas}% <name>
{12pt}% <Space above>
{13pt}% <Space below>
{\itshape}% <Body font>
{}% <Indent amount>
{\bfseries}% <Theorem head font>
{}% <Punctuation after theorem head>
{.5em}% <Space after theorem headi>
{}% <Theorem head spec (can be left empty, meaning `normal')>

\theoremstyle{teoremas}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheoremstyle{definition}% <name>
{12pt}% <Space above>
{12pt}% <Space below>
{}% <Body font>
{}% <Indent amount>
{\bfseries}% <Theorem head font>
{}% <Punctuation after theorem head>
{.5em}% <Space after theorem headi>
{}% <Theorem head spec (can be left empty, meaning `normal')>

\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dist}{\operatorname{dist}}

\hypersetup{pdftitle={How many facets can a 0/1-polytope have?},
            pdfsubject={Bounds for the logarithmic deficit of the maximum facet count}}
\title[Facets of $0/1$-polytopes]{How many facets can a $0/1$-polytope have?}
\date{}

\begin{document}

\begin{abstract}
Let $g(n)$ be the maximum number of facets of a $0/1$-polytope
of dimension $n$. We show that
\[
                \frac{n!}{n^{7/2+o(1)}}\leq g(n)
                          \leq C\,\frac{n!}{n^{5/2}} .
\]
In particular, $\log(n!)-\log g(n)$ has order $\log n$, disproving
a conjecture of Castillo and Ferroni. The upper bound follows from
a local count of the integral facet normals. For the lower bound,
we construct a binary lift of part of the cube in which a single
permutation can give rise to many facets. In counting them we are
led to compute mixed volumes of hypersimplices.
\end{abstract}

\maketitle
\enlargethispage{-\baselineskip}

\section{Introduction}

Denote by $g(n)$ the maximum number of facets that an
$n$-dimensional $0/1$-polytope can have. Fleiner, Kaibel, and
Rote \cite[Corollary~8]{FKR} proved that $g(n)\leq 30(n-2)!$
for all sufficiently large $n$. More recently, Castillo and
Ferroni \cite[Theorem~1.1]{CF} showed that
\[
              g(n)\geq(n-\lceil 2\log_2 n\rceil-1)!
                        \qquad\text{for all }n\geq10 .
\]
What is the order of magnitude of the difference
\[
                 D(n)\coloneqq\log\left(\frac{n!}{g(n)}\right)?
\]
The above bounds leave a gap between $\log n$ and $(\log n)^2$.
In the last section of \cite{CF} the authors conjecture that
$D(n)/(\log n)^2$ has a positive limit. Our main result settles
this question.

\begin{theorem}\label{thm:main}
There exists an absolute constant $C>0$ such that for every
$\varepsilon>0$ and all sufficiently large $n$ we have
\[
                \frac{n!}{n^{7/2+\varepsilon}}\leq g(n)
                         \leq C\,\frac{n!}{n^{5/2}}.
\]
In particular,
\[
 \frac52\leq \liminf_{n\to\infty}\frac{D(n)}{\log n}
 \leq \limsup_{n\to\infty}\frac{D(n)}{\log n}\leq\frac72.
\]
\end{theorem}

A rather curious consequence is that, for all sufficiently large $n$,
\[
                    (n-4)!<g(n)<(n-2)!.
\]
There is only one factorial left between these two bounds.
We do not know on which side of $(n-3)!$ the number $g(n)$ lies.

Let us explain the main difficulty in proving the lower bound.
In the construction of \cite{CF} one starts with the $m!$ maximal
chains of the Boolean lattice on $[m]$. One then uses $p$ additional
coordinates to make each chain give rise to a facet of a
$0/1$-polytope in dimension $n=m+p$. The heights assigned to
the elements of the Boolean lattice are written as subset sums
of a fixed set of $p$ numbers. These numbers are the last $p$
entries of a normal vector, and are the same for all the facets
being counted.

What happens if we allow these $p$ numbers to vary? Up to scaling,
we have $p-1$ degrees of freedom. If we could make each of them
contribute a factor of $n$ to our count, then for $p=O(\log n)$
we would obtain about $m!\,n^{p-1}\sim(n-1)!$ facets. Of course,
the upper bound tells us that this is too optimistic. It turns out
that one can recover all but a polynomial factor in this calculation.

The reader may find it useful to keep in mind where the exponent
$7/2$ comes from. We lose a factor of $n$ because of scaling.
A second factor, arbitrarily close to $n$ on the logarithmic
scale, will allow us to prescribe some equalities without
inadvertently imposing others. Finally, the
heights we use have range $n^{3/2+o(1)}$. We will lose a factor
arbitrarily close to two for each binary digit of this range.
Somewhat surprisingly, it is in counting the different ways of
writing a height in binary that hypersimplices enter the picture.

We begin with the upper bound, which is independent of the
construction. In Section~\ref{sec:paths} we explain how to
obtain equations for a facet normal from a permutation.
Sections~\ref{sec:setup}--\ref{sec:high} are devoted to the
construction, and in Section~\ref{sec:count} we count the facets.

Throughout the paper $[n]=\{1,\ldots,n\}$, $\log$
denotes the natural logarithm, and $\log_2$ denotes the logarithm
to base two.

\section{The upper bound}\label{sec:upper}

Let $\cP\subseteq[0,1]^n$ be a full-dimensional $0/1$-polytope.
This entails no loss of generality, as adjoining a cube vertex
outside the affine span of a polytope gives a pyramid over it.
For a facet $F$ of $\cP$ denote by $u_F$ its primitive outer
normal, and put $\nu_F=u_F/\|u_F\|_2$. We use $|\cdot|$ for
volume in the appropriate dimension, $dS$ for surface area,
and $\pi_i$ for the projection that forgets the $i$th coordinate.
Write $d=n-1$ and put $d\mu=dS/\|u_F\|_2$ on each facet.
Observe that
\begin{equation}\label{eq:area}
 \mu(F)\geq\frac1{d!},\qquad
 \int_{\partial\cP}|\nu_i|\,dS=2|\pi_i\cP|\leq 2,\qquad
 \sum_F\|u_F\|_1\leq 2n!.
\end{equation}
Indeed, take a simplex of dimension $d$ spanned by vertices
of $F$. The vector of signed maximal minors of its edge matrix
is an integer multiple of $u_F$ and its length is $d!$ times
the volume of the simplex. The second assertion follows by
projecting the upper and lower boundaries of $\cP$. Summing
over $i$ gives the last inequality.

The number of integer vectors of $\ell_1$ norm at most $cn^2$ is
bounded by $2^n\binom{\lfloor cn^2\rfloor+n}{n}$. For $c$ small
enough this is exponentially smaller than $n!$. Together with \eqref{eq:area}, this is
essentially the argument of \cite{FKR}. To gain a factor of
$\sqrt n$, we will replace the $\ell_1$ norm by a quantity that
depends on where we are on the boundary of $\cP$. More precisely,
we will cut the cube into boxes. In each box we will still be
able to charge at least $cn^2$ for almost every normal, whereas
the total charge, in the units of \eqref{eq:area}, will drop
from $O(n!)$ to $O(n!/\sqrt n)$.

\subsection{Looking at a small box}

Let $Q$ be a box with sides parallel to the coordinate axes,
center $c_Q$ and side lengths $\ell_1,\ldots,\ell_n$. Assume
its interior meets the interior of $\cP$. Choose $j$ maximizing
\[
             \rho\coloneqq\frac{|\pi_j(\cP\cap Q)|}{|\pi_j Q|},
\]
and let $K=\pi_j(\cP\cap Q)$ and $b$ be its centroid. Define
\[
             H_Q(u)=\max_{y\in K}\ip{\pi_j u}{y-b}.
\]
It is important that $H_Q$ is nonnegative. We first show that we
can afford to measure distances from $b$ even though we shall
average distances from the centers of the boxes.

\begin{lemma}\label{lem:local}
For an absolute constant $C$ we have
\[
 \int_{\partial\cP\cap Q^\circ} H_Q(\nu)\,dS
 \leq \int_{\partial\cP\cap Q^\circ}\ip{\nu}{x-c_Q}\,dS
                      + C\sqrt n\,|Q|,
\]
where $Q^\circ$ denotes the interior of $Q$.
\end{lemma}
\begin{proof}
Complete $b$ to a point $\widetilde b$ of $Q$ by inserting the
lower endpoint of the $j$th interval if $\nu_j\geq0$, and the
upper endpoint otherwise. Since $x$ maximizes $\ip{\nu}{\cdot}$
on $\cP$, we have $H_Q(\nu)\leq\ip{\nu}{x-\widetilde b}$.
Put $z_i=|\widetilde b_i-(c_Q)_i|/\ell_i$. In particular $z_j=1/2$.

After rescaling $\pi_j Q$ to the centered unit cube, the image of
$K$ has volume $\rho$ and its centroid has length $\|\pi_j z\|_2$.
The mean square of any unit linear functional on this cube is
$1/12$. Applying this to the direction of the centroid gives
$\rho\|\pi_j z\|_2^2\leq1/12$. On the other hand, by the choice
of $j$, the integral of $|\nu_i|$ over the surface in question
is at most $2\rho |Q|/\ell_i$. Hence replacing $\widetilde b$
by $c_Q$ costs at most $2\rho|Q|\sum_i z_i=O(\sqrt n\,|Q|)$.
\end{proof}

\subsection{Choosing the boxes}

Choose $s$ uniformly in $[1/4,3/8]$. Cut the unit interval at
\[
             s2^{-i}\quad\text{and}\quad 1-s2^{-i},
                    \qquad i=0,1,\ldots,
\]
and use this same dissection on each axis. Denote the resulting
collection of boxes by $\cQ_s$. If $m_s(t)$ is the midpoint
of the interval containing $t$, put $\phi(t)=\E(t-m_s(t))$.

The reason for randomizing the dissection is quite simple.
The function $\phi$ vanishes at both endpoints and is Lipschitz
with an absolute constant. Indeed, on the left half, the jump of
$m_s$ at $s2^{-i}$ is at most $2^{-i}$. Its location is uniform
on an interval of length $2^{-i}/8$, and these intervals are
disjoint. Thus the expected increase of $m_s$ on any interval
is at most eight times its length. The endpoint limits follow
from the definition.

Apply the divergence theorem to the vector field with entries
$\phi(x_i)$. A facet contained in the boundary of the cube
contributes zero, and all other facets meet the cuts in sets of
surface area zero. We obtain
\begin{align*}
 \E\sum_{Q\in\cQ_s}\int_{\partial\cP\cap Q^\circ}
                         \ip{\nu}{x-c_Q}\,dS
 &=\int_{\cP}\sum_{i=1}^n\phi'(x_i)\,dx\\
 &\leq\left(\int_{[0,1]^n}\Big(\sum_i\phi'(x_i)\Big)^2
                  dx\right)^{1/2}=O(\sqrt n).
\end{align*}
The last equality follows from $\int_0^1\phi'=0$, so that all
cross terms disappear. By Lemma~\ref{lem:local} we may fix a
dissection $\cQ$ for which
\begin{equation}\label{eq:budget}
 \sum_{Q\in\cQ}\int_{\partial\cP\cap Q^\circ}
                         H_Q(u_F)\,d\mu=O(\sqrt n).
\end{equation}
Here and below we omit the boxes with empty interior intersection.

\subsection{Counting the normals}

Our aim is to show that $H_Q(u_F)\geq cn^2$
with very few exceptions. The geometric fact that we use is the following consequence
of the Blaschke--Santal\'o inequality. If $L\subseteq\R^d$ is
a convex body with centroid the origin, then
\begin{equation}\label{eq:polar}
      |L|\,|L^*|\leq(C/d)^d,\qquad
      L^*=\{y:\ip{x}{y}\leq1\text{ for all }x\in L\}.
\end{equation}
We recall a short proof at the end of this section.

First discard the boxes of volume less than $e^{-An}$, where $A$
is a sufficiently large absolute constant. To see how little is
lost, note that the sum of the square roots of the lengths of
the intervals in our dissection is bounded by an absolute
constant $B$. In any coordinate projection, the distinct boxes
$R$ of volume below $e^{-An/2}$ thus have total volume at most
\[
                   e^{-An/4}\sum_R\sqrt{|R|}
                      \leq e^{-An/4}B^d\leq e^{-2n}.
\]
A noncoordinate facet has at least two nonzero normal entries,
say $i$ and $j$. Since $|\pi_iQ|\,|\pi_j Q|\leq |Q|$,
one of the two projections of a discarded box is small enough.
On the facet $d\mu\leq|\nu_i|\,dS$ and likewise for $j$.
Projecting and summing over all possible coordinates gives a
total discarded measure of at most $2ne^{-2n}$.

There are at most $e^{An}$ remaining boxes. We may also discard
those with $\rho<e^{-3An}$, losing at most another $2ne^{-2n}$
by the same projection argument. In every remaining box we have
$|K|\geq e^{-4An}$. Put $L=K-b$. If $w\in\Z^d$ satisfies
$\max_{y\in L}\ip{w}{y}\leq cn^2$, then
\[
           w+[-1/2,1/2]^d\subseteq(cn^2+d/2)L^*
\]
since $L\subseteq[-1,1]^d$. These unit cubes have disjoint
interiors. We can assume $\|u_F\|_1\leq n^3$ at the expense
of at most $2n!/n^3$ facets by \eqref{eq:area}. Allowing for
the forgotten entry of $u_F$ and all the boxes, \eqref{eq:polar}
bounds the number of possible normals with $H_Q(u_F)\leq cn^2$ by
\[
       (2n^3+1)e^{5An}\left(\frac{C(cn^2+d/2)}d\right)^d.
\]
Choosing $c>0$ small enough makes this less than $e^{-n}n!$.
Each outer normal accounts for at most one facet.

Remove these facets and the at most $2n$ coordinate facets. If
$N$ facets remain, \eqref{eq:area} and \eqref{eq:budget} give
\[
              \frac N{(n-1)!}\leq 4ne^{-2n}
                             +\frac{O(\sqrt n)}{cn^2}.
\]
Adding back the discarded facets proves the upper bound in
Theorem~\ref{thm:main}.

\begin{remark}
For completeness, here is Lehec's argument \cite{Lehec} for
\eqref{eq:polar}. We show that $f(x)g(y)\leq e^{-\ip{x}{y}}$
implies $\int f\int g\leq(2\pi)^d$ if one of the two functions
has centroid zero. It suffices to work with bounded functions
positive and continuous inside bounded open convex supports and
zero elsewhere. Indeed we will take $f=\one_{dL^*}$ and
$g=e^{-d}\one_L$, ignoring boundaries.

On the positive half-line, $a(s)b(t)\leq e^{-st}$ gives
$\int a\int b\leq\pi/2$. To see this, let $s(u),t(u)$ be the
quantiles of the two normalized densities for $0<u<1$. Then
\[
 \sqrt{\textstyle\int a\int b}
   =\sqrt{a(s)b(t)s't'}\leq e^{-st/2}(\sqrt{st})'.
\]
Integrate in $u$ and use the Gaussian integral.

Now suppose $g$ has centroid zero. Bisect the mass of $f$ by
a hyperplane and let $z$ be its intersection with the line
through the centroids of the two halves. Replace $f(x)$ by
$f(z+x)$ and $g(y)$ by $g(y)e^{\ip{z}{y}}$. The hypothesis
is preserved and $\int g$ can only increase by Jensen's
inequality. By a linear change of coordinates and its inverse
transpose we may take the bisecting plane to be $x_d=0$ and
the line to be the last axis. Integrate both functions in their
last variable over the positive half-line. The resulting two
functions satisfy the same inequality in dimension $d-1$ with
an extra factor $\pi/2$ by the preceding calculation, and the
first has centroid zero. The same holds on the negative half-line.
By induction, starting in dimension zero, each product of
half-integrals is at most $(\pi/2)(2\pi)^{d-1}$. Since the two
halves of $f$ have equal mass, this proves the assertion.
\end{remark}

\section{How to obtain several facets from a permutation}\label{sec:paths}

We turn to the lower bound. Let $n=m+p$. For some of the vertices
$v$ of the $m$-dimensional cube we choose a nonempty set
$Y(v)\subseteq\{0,1\}^p$, and we consider
\[
          \cP=\conv\{(v,y):v\text{ chosen},\ y\in Y(v)\}.
\]
We call the elements of $Y(v)$ the \emph{labels} of $v$. Given
$w\in\R^p\setminus\{0\}$, put $H(v)=\max_{y\in Y(v)}\ip{w}{y}$.
An affine function $A$ majorizing $H$ gives a valid inequality
\[
                        \ip{w}{y}\leq A(x).
\]
Call a labelled vertex tight if equality holds. Suppose that the
tight vertices project onto a set affinely spanning $\R^m$.
An affine dependence among their projections gives an equation
on $w$. Indeed,
\begin{equation}\label{eq:dependence}
 \sum_i c_i v_i=0,\quad\sum_i c_i=0
           \qquad\Longrightarrow\qquad
                   \left\langle w,\sum_i c_i y_i\right\rangle=0 .
\end{equation}
If we get $p-1$ independent equations and there is a strict
inequality at some vertex, then $\cP$ is full dimensional and
we have a facet. This follows by considering the kernel of the
projection on the direction space of the equality face.

A chain in the Boolean lattice gives a simplex and hence no
equations at all. Here is a simple way around this difficulty.
Color the steps of the chain red and blue. In a block of $a+b$
consecutive steps remember the order within each color, but
forget how the $a$ red and $b$ blue steps interleave. The
possible prefixes now give the vertices of a product of two
simplices, of dimensions $a$ and $b$. We will refer to this
product as a \emph{grid}. The number of orders we have forgotten
equals the normalized volume of the grid, namely
\[
                           V=\binom{a+b}{a}.
\]

\subsection{Grids and cycles}\label{sec:cycles}
Index the vertices of a grid by pairs $(i,j)$, viewed as edges
of a complete bipartite graph. An affine function on the grid
has the form $p_i+q_j$. By a \emph{cell} we will always mean
a full-dimensional cell of the upper subdivision induced by
the heights. In other words, the tight pairs of a majorant
$p_i+q_j$ must form a connected spanning graph. To see this,
use barycentric coordinates on each factor. The vertices are
the columns of a bipartite incidence matrix. Deleting one row,
the maximal minors are $0$ on edge sets containing a cycle,
and $\pm1$ on spanning trees by successive removal of leaves.
These determinants also give the normalized simplex volumes,
as the coordinates on the undeleted side sum to one.

Thus a tree gives a unimodular simplex, and a cycle gives
precisely the kind of equation we seek, by taking alternating
sums in \eqref{eq:dependence}. We also allow parallel edges
when two labels of a vertex are tight. A connected spanning
graph with just one cycle of length $2l$ gives a cell of
normalized volume $l$. Indeed, deleting one edge of a fixed
alternating class in all $l$ ways triangulates the cell. One
can adjust the coefficients of any convex combination along
the dependence until the smallest coefficient in that class
becomes zero. Generically this minimum is unique.

We record one useful example. If the rows and columns are
ordered and the heights satisfy
\begin{equation}\label{eq:rectangle}
       H_{ij}+H_{i'j'}>H_{ij'}+H_{i'j}
                         \qquad(i<i',\ j<j'),
\end{equation}
then the cells are precisely the staircase paths. Indeed, two
incomparable entries cannot both be tight. Thus each cell is a
maximal chain, and all $\binom{a+b}{a}$ chains occur by volume.

\subsection{Why we use pairs of coordinates}

There is a second difficulty with the usual maximal chains.
The triangular numbers used as heights in \cite{CF} have range
of order $m^2$. We would like to save a factor of $\sqrt m$.
The following modification of the paths will do this.

Partition the $m$ coordinates into ordered pairs and possibly
a singleton. On a pair $(x,y)$ define the rank $T$ and the
quantity $P$ by
\[
\begin{array}{c|rrrr}
 (x,y)&00&10&01&11\\ \hline
 T=x+2y&0&1&2&3\\
 P=2y(1+x)&0&0&2&4 .
\end{array}
\]
On a singleton put $T=x$ and $P=0$, and extend by addition.
Consider the two paths
\[
  00\longrightarrow10\longrightarrow01,\qquad
  10\longrightarrow01\longrightarrow11 .
\]
They use the same two steps $(1,0)$ and $(-1,1)$, in opposite
orders. Consequently every permutation of the $m$ named steps
gives a path $v_0,\ldots,v_m$, including the step $0\to1$ on
a singleton if present. The starting vertex is determined by
the permutation. The steps form a lattice basis and each raises
$T$ by one.

Give the steps independent uniform times in $[0,1]$. At time
$t$, the expected rank of one pair is $1/2+2t$. If exactly one
step has been taken, the expected value of $P$ is one, and if
both have been taken, it is three. Hence
\[
  \E T=m(1/4+t)+O(1),\qquad \E P=m(t+t^2/2)+O(1).
\]
The point of this choice is the identity
\begin{equation}\label{eq:cancellation}
             2(1/4+t)^2+3(1/4+t)-4(t+t^2/2)=7/8.
\end{equation}
It suggests using $2T^2+3mT-4mP-7m^2/8$ as our height.
Along a typical path the two terms of order $m^2$ cancel to
within $m^{3/2+o(1)}$.

\subsection{Putting the grids together}

Write $L=\log n$. In what follows $m=n-O(L)$, $h=n^{o(1)}$
is an integer with $h/L\to\infty$, and $U$ is a multiple of
$16$ with $U=n^{o(1)}$ and $h=o(\sqrt U)$. Color whole pairs
and the possible singleton red or blue, as evenly as possible.
Write $T=R+B$ and $P=P_R+P_B$ for the two contributions.

In the interval
\[
             [m/4+10\sqrt m\,L,\ 5m/4-10\sqrt m\,L]
\]
place as many disjoint closed intervals of $d=2h-2$ steps
with integer endpoints as possible, leaving one step between
consecutive intervals. We call them blocks. In the function
\[
            f_0(T)=U\left(\tfrac32T^2+3mT-\tfrac78m^2\right)
\]
replace the graph over each block by its chord, obtaining $f$.
We use the height
\begin{equation}\label{eq:height}
          F=f(T)+U(R^2+B^2)-4UmP .
\end{equation}
Before taking chords this is the height suggested by
\eqref{eq:cancellation} multiplied by $U$, plus $U(R-B)^2/2$.
The reason for taking chords is that on each grid $F$ becomes
a sum of a row function and a column function. Explicitly, on
a block with $f(T)=a+bT$ put
\[
           F_R=a/2+bR+UR^2-4UmP_R
\]
and define $F_B$ analogously. Off the blocks use the line of
either incident step, chosen once and for all at each rank.
Thus $F_R+F_B=F$. Retain precisely the cube vertices for which
\[
       |F_R|,|F_B|\leq W,\qquad W=U\lceil n^{3/2}L^2\rceil .
\]

On a path traversing all the blocks, forget the interleavings
in each block, as above. Call the resulting data an \emph{order}.
The grids consist of the two independent prefixes within a block
after all earlier steps have been taken. A pair is monochromatic,
so its initial state is unaffected by forgetting the interleavings.

\begin{lemma}\label{lem:orders}
For all sufficiently large $n$ there is a collection of orders
with the following properties.
\begin{enumerate}[(i)]
\item The blocks are strictly between the endpoints of the path,
each grid has both dimensions in $[h/2,3h/2]$, and all the grid
vertices and intervening path vertices are retained.
\item The sum over these orders of $\prod V$, with one factor
per grid, is at least $m!/2$.
\end{enumerate}
Moreover, there are more than $n^3$ retained vertices.
\end{lemma}
\begin{proof}
We will use the following elementary estimate. Suppose that $X$
is a function of $N$ independent choices and that replacing one
choice changes $X$ by at most $c$. Then
\[
              \Prob(|X-\E X|\geq t)\leq 2\exp(-t^2/(2Nc^2)).
\] Indeed, the successive changes of its conditional mean are
centered and bounded by $c$, so their conditional exponential
moments at $s$ are at most $\cosh(sc)\leq e^{s^2c^2/2}$.
Multiply these estimates and optimize Markov's inequality.
The same proof works when exposing $N$ positions of a uniform
permutation if a transposition changes the function by at most
$c$, by coupling completions by a transposition.

For each color the rank and $P$ are sums of independent
bounded contributions from the pairs. At all times $j/m$,
$0\leq j\leq m$, they are within $\sqrt m\,L$ of their means
with probability $1-o(1)$. By monotonicity this holds with
an additional $O(1)$ error at all times. In particular all
blocks are traversed. By \eqref{eq:cancellation} we have
$F=O(Un^{3/2}L)$ along the path, since the chord error is
$O(Uh^2)$. The same bound holds for $F_R-F_B$ since
$b=O(Um)$ and $R-B,P_R-P_B=O(\sqrt m\,L)$. Moving to any
vertex of a grid from its first corner changes the ranks and
penalties by $O(h)$, so both heights are still within the cutoff.

The number of red steps in any window of $d$ positions has
mean $d/2+O(1)$. The same tail estimate, applied to all windows,
gives the dimension bounds except with probability $O(me^{-ch})$.
Each order accounts for exactly $\prod V$ permutations.
Finally, the initial vertex is uniform on $2^{\lfloor m/2\rfloor}$
possibilities, of which a fraction $1-o(1)$ are retained.
\end{proof}

\begin{lemma}\label{lem:glue}
Suppose that, up to an additive constant, the actual heights
on the retained set satisfy
\[
                H(v)=\gamma F(v)+O(\sqrt U),
                           \qquad 1/2\leq\gamma\leq2 .
\]
For an order of Lemma~\ref{lem:orders} choose a cell in each
grid. There is a common affine majorant whose tight vertices
are precisely those of the chosen cells and the path vertices
outside the closed blocks. They affinely span $\R^m$ and there
is a strict inequality at some retained vertex. For fixed
heights the majorant determines the order and the cells.
\end{lemma}

\begin{proof}
Subtract the additive constant. On each grid use the majorant
of the chosen cell. After subtracting $\gamma F$, its values
are $O(h\sqrt U)=o(U)$ everywhere on the grid. Indeed, the
potentials can be computed along a tight spanning tree by
alternating sums of at most $d+1$ errors.

Use the values of these majorants at the extreme corners of each
grid and the actual heights at the remaining path vertices.
Prescribe the corresponding increments on the single steps
between grids, and within each grid use the successive differences
of the row and column potentials. Since the steps are a basis,
this and the initial value determine an affine function $A$.
The increments telescope, so $A$ agrees with all the grid
majorants. Notice why we left a step between consecutive grids.
An extreme corner need not be tight.

To check the inequality elsewhere, minimize the slack
$A-\gamma F$ on the whole cube, allowing intermediate vertices
that were discarded. Call the increment of $A+4\gamma UmP$
the cost of a transition. A used step reaching absolute rank
$T$ and rank $t$ in its color has cost
\[
       \gamma\big(f(T)-f(T-1)+U(2t-1)\big)+o(U).
\]
These costs are strictly increasing within each color, with
gaps of order at least $U$. On the whole cube the expression
in parentheses lies between $3Um$ and $9Um+O(U)$, since the
maximum ranks are $3m/2+O(1)$ and $3m/4+O(1)$ respectively.
Along $00,10,01,11$ the first and last transitions have the
same increment of $A$, but the latter costs $8\gamma Um$ more.
Thus unused first transitions are cheaper than every marginal
in the displayed range, and unused last transitions are dearer.

If a color rank is below its initial value, add a missing unused
first transition. If above its final value, delete an extra unused
last transition. Each change decreases the slack by at least $cU$.
Once both ranks are in range, the cheapest way to attain them
is to take the two color prefixes. Indeed, the cheapest transitions
in each color include all unused first transitions, followed by
the used steps in their order, and respect the order within each
pair. Any other choice costs at least $cU$ more.

If the prefixes violate the block order, replace a last chosen
step in a later block by a first missing step in an earlier one,
regarding single steps as blocks of length one. The colors differ.
The total rank is unchanged and the two color marginals cancel
against the change of $U\gamma(R^2+B^2)$. The slopes of $f$
on different blocks differ by at least $3U$. Thus the slack
again decreases by at least $cU$. We end at a grid vertex or a
path vertex, where the slack is at least $-O(\sqrt U)$. This
proves strictness elsewhere by the hypothesis. There are only
$O(nh)$ vertices on the grids and the path, so strictness does
occur.

The tight vertices span each grid and hence span a whole path.
To recover the order, start at the tight vertex of least rank
and express all differences from it in the step basis. This
recovers the sets of steps taken. Within a block, their intersection
and union give the two extreme corners, and restriction to either
color gives every prefix, since a spanning tree meets every row
and column. Successive set differences recover the remaining steps.
\end{proof}

\section{Writing the heights in binary}\label{sec:setup}

The objective of the next three sections is to choose $p=O(\log n)$
and the labels so that, for each order of Lemma~\ref{lem:orders},
we obtain in expectation at least
\begin{equation}\label{eq:objective}
                  n^{p-7/2-\varepsilon}\prod_{\text{grids}}V
\end{equation}
different facets. Recall that $m=n-p$, so that summing over the
orders will give the desired bound up to a constant factor.

We stress that the labels are chosen at random once and for
all, before we consider any order. In particular,
if a vertex belongs to the grids of two different orders, its
labels are the same in both. This is possible because its rank
identifies the block and its red and blue ranks identify the row
and the column. We use the latter ranks modulo $M=4h$, as there
are fewer than $M$ consecutive ranks on either side of a grid.

We will make two choices, a small positive number $\eta<1/10$
and a large multiple $k$ of four. They will remain fixed as $n$
tends to infinity. The first determines how unlikely we require
an extra equality to be. The second is the number of copies we
will have of each large power of two. Put
\[
 q=\left\lceil e^{L^{1/3}}\right\rceil,\quad h=q^3,\quad
 r=\left\lceil\frac{(1+\eta)L}{\log q}\right\rceil,\quad
 s=\left\lfloor\frac{q^2}{L^2}\right\rfloor .
\]
In particular $q^r=n^{1+\eta+o(1)}$. We will use the large
integer $\Lambda=h^{10k}$ to separate the contributions to a
height. Any fixed power of $\Lambda$ is $n^{o(1)}$. Set
\[
 I=\lceil 12\log_2\Lambda\rceil,\qquad
 U=2^{4I},\qquad Q=\lceil\log_2(4W)\rceil,\qquad N=Q-I+1,
\]
where $W=U\lceil n^{3/2}L^2\rceil$ as before.
Thus $N=(3/2+o(1))\log_2 n$.

The entries of $w$ will be called \emph{weights}. Selecting a
subset of them means taking the binary label supported on that
subset. We refer to the sum of the selected weights as its score.
We start with the following tentative values.
\[
\begin{array}{lcc}
\toprule
 \text{weights}&\text{number}&\text{tentative value}\\ \midrule
 u_1,\ldots,u_r &r&0\\
 w_{j,a},\quad 0\leq j<I,\ a\in[3]&3I&2^j\\
 w_{j,a},\quad I\leq j\leq Q,\ a\in[k]&kN&2^j\\
\bottomrule
\end{array}
\]
We call the last two groups the low and high levels, respectively.
Write $x_j=w_{j,1}$ and normalize by setting $x_I=2^I$.
We have $p=r+3I+kN=O(L)$, which determines $m=n-p$.

By the choice of chords in \eqref{eq:height} and the divisibility
of $U$ by $16\cdot 2^I$, the two integers $F_R+W$ and $F_B+W$
are multiples of $2^I$. Denote their
binary digits by $a_j$ and $b_j$ for $I\leq j\leq Q$.
On a grid the former depend only on the row, the latter only
on the column. In every label we will select a set of high weights
of total tentative value
\begin{equation}\label{eq:binary}
       \sum_{j=I}^Q 2^j(k/2+a_j+b_j)
                = F+2W+\frac k2\sum_{j=I}^Q 2^j .
\end{equation}
The constant on the right will give us room to choose different
copies of the same power of two.

There are $(1+o(1))n/(d+1)$ blocks. Use a fraction $1/L$ of them,
rounding down, for the first $r+3I$ equations. Use the others
for the remaining $kN-1$ equations. On blocks of the first kind
and outside the blocks simply use $k/2$ fixed copies and two
further fixed copies for the two digits at each high level,
avoiding $x_I$. This leaves $x_I$ available for one additional
use with the low levels. Off the blocks the high weights in
\eqref{eq:binary} give the entire label.

It will be convenient to count choices on a grid in units of
its normalized volume $V$. A grid in which we use only trees
should contribute one unit, whereas a grid in which we impose
an equation should contribute about $d+1$ units. The latter
factor cancels the denominator in the number of blocks. There
will be one exception to this rule. For each of the first $r+3I$
equations we will get about $(d+1)/q$ units instead. The cost
is $q^{r+3I}=n^{1+\eta+o(1)}$.

\section{The first equations}\label{sec:first}

We need $p-1$ independent equations for a facet normal.
The presence of an additional equation in a grid can be costly.
Indeed, a cell with a cycle of length $2l$ occupies the volume
of $l$ trees but contributes only one choice. To retain almost
all the volume in the other grids, we shall use the first
equations to make coincidences of subset sums very unlikely.

For a positive integer $s$ let
$\xi_s$ have the distribution of the difference of two independent
$\operatorname{Bin}(s,1/2)$ random variables. Put
\[
        p_s(u)=\max_t\Prob\left(\sum_{i=1}^r X_i u_i=t\right),
\]
where the $X_i$ are independent copies of $\xi_s$. The maximum
is attained at zero, by Cauchy--Schwarz applied to the difference
of two identically distributed independent sums. Also $p_s(u)$
is nonincreasing in $s$, by convolution.

\subsection{Arranging the rows and columns on a circle}

Divide the rows and columns of a grid into $q$ groups according
to their residues modulo $q$. We allow a row in group $g$ to
meet columns in groups $g$ and $g+1$, with the indices taken
modulo $q$. Thus, at the level of groups, the allowed edges
form a single cycle. This will give us control of the alternating
sum of the labels even though we cannot predict which individual
edges occur in the cycle of a cell.

More precisely, give a residue $i\in\{0,\ldots,M-1\}$ position
\[
             \frac Mq(i\bmod q)+\lfloor i/q\rfloor .
\]
Repeat both lists with period $M$. For an allowed edge $e$ use
positions $i_e,j_e$ in the two lists such that the group numbers
are $g,g+\delta$, with $\delta=0,1$, before reduction modulo $q$.
This specifies the positions up to a common period. Put $\chi_e=1$
when the edge goes from group $q-1$ to group zero and put
$\chi_e=0$ otherwise. Denote the grid vertex by $v_e$ and set
\[
       X=\conv\{v_e:e\text{ allowed}\},\qquad
       Z=\conv\{(v_e,\chi_e):e\text{ allowed}\}.
\]
The following lemma is the reason for using a circle. Volumes
in its statement are normalized, i.e., multiplied by the
factorial of the dimension in lattice coordinates.

\begin{lemma}\label{lem:circle}
Suppose both dimensions of the grid belong to $[h/2,3h/2]$.
Then $X$ has volume at least $(1-e^{-cq})V$ and $Z$ has
volume between $(d+1)V/(5q)$ and $(d+1)V/q$.
Give the allowed edges heights
\[
             -(i_e-j_e)^2+\omega_{g,\delta}+e'_e,
                         \qquad |e'_e|\leq1/10.
\]
The upper subdivision of $Z$ is a unimodular triangulation
independent of the errors and the real numbers $\omega_{g,\delta}$.
Each maximal simplex projects to a connected spanning graph with
one cycle. Its alternating sum, with suitable sign, acts on any
array constant on group pairs by
\begin{equation}\label{eq:circle}
             \omega\longmapsto
                       \sum_{g=0}^{q-1}(\omega_{g,1}-\omega_{g,0}).
\end{equation}
On $X$ the cells which are not trees are precisely the projections
of those maximal simplices for which the alternating sum of the
heights is zero.
\end{lemma}

\begin{proof}
A point of the product prescribes row and column masses.
Write $R_g,C_g$ for their sums in group $g$ and $f_g$ for
the mass sent from group $g$ to group $g+1$. The conditions are
\[
             0\leq f_g\leq R_g,\qquad
             f_g-f_{g-1}=R_g-C_g .
\]
They suffice, since each group-pair mass can be distributed
proportionally to the two marginals inside the groups. The
last coordinate of $Z$ is $f_{q-1}$. Its range has length at
most $\min R_g\leq1/q$.

For a uniform point of the product, except with probability
$e^{-cq}$, the mass of the first $j$ groups on either side is
within $1/(100q)$ of $j/q$ for every $j$. Indeed group sizes
differ by at most one, so the means have error $O(q/h)$.
The sum of $i$ out of $a+1$ uniform simplex coordinates has
the distribution of the $i$th order statistic of $a$ independent
uniform points of $[0,1]$, by taking spacings. The assertion
follows by applying the binomial tail bound at the two endpoints
of each test interval, since $h/q^2=q$. On this event every
$f_{q-1}\in[1/(4q),1/(2q)]$ works. Integration gives the volume
bounds, including the factor $d+1$ for the extra dimension.

For a supporting function on $Z$ the tight entries satisfy
$p_i+q_j=H_e+\lambda\chi_e$, with $\geq$ elsewhere, where
$H_e$ denotes the given height. The periodic list of tight
pairs is a chain in the two positions. Indeed, if $i<i'$ but
$j>j'$, uncrossing is allowed, and either the rows belong to
the same group or the columns do. All group terms cancel and
the gain $2(i'-i)(j-j')$ exceeds the possible error.

In one period of a chain we have $a+1$ row advances and $b+1$
column advances, counting only available positions. There are
at most $d+2$ entries, and full dimension on $Z$ forces equality.
Thus we advance one position on one side at a time. The projected
graph is connected and spanning, with one cycle.

Sum the differences of successive vertices over the column
advances. On the grid this gives zero, as the row stays fixed
and the column differences telescope. On group terms it gives
\eqref{eq:circle}, since at the advance from group $g$ to $g+1$
the row belongs to group $g$. In particular the sum on $\chi$
is one. The coefficients are $0,\pm1$, so this is the primitive
cycle relation. Deleting a cycle edge gives a tree, and expanding
in the last coordinate now gives determinant $\pm1$. This proves
unimodularity. The triangulation stays the same since it is
simplicial throughout a connected parameter space and all
inequalities off each simplex are strict.

Finally a nontree cell on $X$ also has $d+2$ entries by the
same chain argument, with $\lambda=0$. Conversely a maximal
simplex of $Z$ has a unique $\lambda$, which is zero exactly
when the alternating sum of the heights vanishes.
\end{proof}

\subsection{The labels on the first blocks}

Put $\ell=3I$. Instead of the low weights use the $\ell$
differences
\begin{equation}\label{eq:low}
       w_{j,2}-x_j,\quad w_{j,3}-x_j,\quad
       x_{j+1}-x_j-w_{j,2}\qquad(0\leq j<I),
\end{equation}
and denote their vector by $z$. With $\alpha=x_I/2^I$ we have
\begin{equation}\label{eq:back}
            w_{j,a}=2^j\alpha+d_{j,a}\cdot z,\qquad
                         \|d_{j,a}\|_1\leq3 .
\end{equation}
Indeed $x_{j+1}-2x_j$ is a sum of two differences, so one
can solve backwards by a geometric series. We shall also use
the fact that solving forwards from $x_0$ gives integer
coefficients.

Independently in each block choose an integer $T_0$ uniformly
in $[-\Lambda^2,\Lambda^2]$. At every entry include in the
label the binary expansion, using one low copy per digit, of
\begin{equation}\label{eq:price}
      \Lambda^4+
        \begin{cases}
           -\Lambda(i_e-j_e)^2+T_0\chi_e &\text{if allowed},\\
           -\Lambda^4 &\text{otherwise}.
        \end{cases}
\end{equation}
This is in $[0,2^I)$. We specify below which copies to use.

Independently draw a vector $(A,B,b)$ of lengths $r,\ell,1$
whose entries have law $\xi_s$ conditioned on absolute value
at most $\lfloor q/(\ell+1)\rfloor$. This truncation has
probability cost $o(1)$ even for all the blocks together, by
the binomial tail bound and $\ell=O_k(L^{1/3})$. We want the
additional contribution on \emph{every} cycle of
Lemma~\ref{lem:circle} to be
\begin{equation}\label{eq:offset}
                      A u+B z+b x_0 .
\end{equation}
Here and below coefficient vectors such as $A$ are rows.

Call the edges from group $g$ to $g+1$ forward and those from
$g$ to $g$ diagonal. To obtain $A_i u_i$, use $|A_i|$ row
groups and select $u_i$ on forward edges only for $A_i>0$,
and on diagonal edges only for $A_i<0$. These groups may be
reused for other entries of $A$.

For each of the $\ell+1$ remaining coefficients reserve
$\lfloor q/(\ell+1)\rfloor$ row groups, disjointly and
\emph{before} drawing the coefficients. Each variable in
\eqref{eq:low}, as well as $x_0$, is the difference of two
subset sums, one of which may be empty. For a coefficient $c$
use $|c|$ of its groups. Select the first subset on forward
edges and the second on diagonal edges, interchanging them
when $c<0$. For instance, for a positive occurrence of
$x_{j+1}-x_j-w_{j,2}$ we select $x_{j+1}$ on forward edges
and both $x_j$ and $w_{j,2}$ on diagonal edges. This gives
\eqref{eq:offset} by \eqref{eq:circle}.

In the unused groups make no selection for that coefficient.
On forbidden edges always use the diagonal choice of the row
group, also for the entries of $A$. In any one group the two
subsets together use at most two copies per low level. Thus
we can write \eqref{eq:price} on a third copy at each level,
fixed independently of $(A,B,b)$. The position $x_I$ was left
free for the last difference in \eqref{eq:low}.
There is just one label per vertex in these blocks.

\subsection{What the first blocks contribute}

Write $t=r+\ell$. Fix one order from Lemma~\ref{lem:orders}.
Choose $t$ distinct blocks of the first kind and in each one
choose any maximal simplex of $Z$. In each selected block take
the alternating sum of the price in \eqref{eq:price}, evaluated
using \eqref{eq:back}. This gives $m_i\alpha+F_i z$ where
\[
       m_i=T_{0,i}+c_i,\qquad |c_i|\leq\Lambda h^4,
                            \qquad \|F_i\|_1=O(hI).
\]
Indeed the cycle has at most $2h$ edges, and its sum on $\chi$
is one. Both $c_i$ and the rule giving $F_i$ from $T_{0,i}$
are independent of the random vectors in \eqref{eq:offset}.
The actual high scores of \eqref{eq:binary} cancel since they
are additive on the grid. Writing $F$ for the matrix of the
rows $F_i$ in this calculation, we obtain
\begin{equation}\label{eq:system}
             A u+(F+B)z+m'\alpha+b x_0=0,
                      \qquad m'=(m_i)_{i=1}^t .
\end{equation}

\begin{lemma}\label{lem:random}
With probability at least $n^{-o(1)}$, the system
\eqref{eq:system} with $\alpha=1$ has a unique solution, and
\[
             \|u\|_2\leq\Lambda^3,\qquad
             \|z\|_2\leq h^3,\qquad
             p_s(u)\leq n^{-1-\eta/2}.
\]
The estimate is uniform over the chosen simplices.
\end{lemma}

We defer the proof for a moment and finish the count for the
first blocks. Subtract the additive high scores and the diagonal
choice of each reserved row group. On the allowed entries we
are in the situation of Lemma~\ref{lem:circle} after dividing by
$\Lambda$. Indeed the error of the binary price is $O(Ih^3)$
by \eqref{eq:back}, and all other changes are group terms.
Before division the scores, after removing also the common
$\Lambda^4$, are bounded by $O(r\Lambda^3)$ on allowed entries.
Interpolation along a spanning tree bounds the majorant by
$O(hr\Lambda^3)$ in absolute value everywhere. Thus the
forbidden entries of score $-\Lambda^4$ are strictly below it.
In particular, each selected cycle gives the required cell.

In an unselected block of the first kind a specific simplex of $Z$ can give a
cycle only if $Au$ takes one prescribed value, after fixing
all other data in the block. The probability is at most
$(1+o(1))p_s(u)$, allowing for truncation. Each such cell costs
at most $h$ units of normalized volume. Thus the expected sum,
over unselected blocks, of the fractions of volume lost to
cycles or to the complement of $X$ is at most
\[
                 n\left(e^{-cq}+O(h^2 n^{-1-\eta/2})\right)=o(1).
\]
All remaining cells are trees. If the lost fractions are
$\delta_i$, their product of retained fractions is at least
$1-\sum_i\delta_i$.

There are $\asymp n/((d+1)L)$ blocks of the first kind.
After dividing by $\prod V$ over these blocks, the expected
number of choices is consequently at least
\begin{equation}\label{eq:firstcount}
   n^{-o(1)}\binom{\lfloor cn/((d+1)L)\rfloor}{t}
             \left(\frac{d+1}{5q}\right)^t
                  \geq n^{t-1-\eta-o(1)}.
\end{equation}
Here $t\log L=o(L)$ and $t\log q=(1+\eta+o(1))L$.
Each count refers to specified cells, so no independence
between different selections is needed.

\subsection{The probability of an extra equation}

\begin{proof}[Proof of Lemma~\ref{lem:random}]
Let us first take care of the size of the solution. We use
the following observation. Project $j$ independent columns of
length $t$ onto a fixed $j$-dimensional subspace. Suppose their
entries are independent translates of our truncated variables.
With probability $1-o(1)$ the resulting matrix has least
singular value at least $1/(4t)$. Indeed, condition on all but
one of the columns and take a unit vector in the subspace
perpendicular to the others. Some coordinate has absolute value
at least $1/\sqrt t$. Conditioning also on all other entries
of the remaining column, the probability of a scalar product
of absolute value less than $1/(4\sqrt t)$ is $O(1/\sqrt s)$,
by the central binomial coefficient. Take a union bound and,
in any unit linear combination, consider a coefficient of
largest absolute value.

Apply this observation to the first $r$ rows of $A$ and fix a
successful $A$. Let $\pi$ denote orthogonal projection onto
$\ker A^t$ of dimension $\ell$, where the superscript denotes
transpose. We claim that
\[
           \Prob(\|\pi m'\|_2\leq\sqrt\ell)
                        \geq e^{-O(t)}\Lambda^{-O(\ell)}
                        =n^{-o(1)}.
\]
Indeed, project all integer points of $[0,\Lambda^2/4]^t$
and cover their images by $\Lambda^{O(\ell)}$ unit cubes in
orthonormal coordinates. In a most populated cube subtract
one fixed preimage from all the others. The resulting distinct
points belong to the support of $m'$ since $|c_i|=o(\Lambda^2)$.
This proves the claim by uniformity.

Fix such prices and expose $b$. Write $x_0=\alpha+D z$ as in
\eqref{eq:back}. Apply the observation once more, this time
to the projection of $F+B+bD$. Projecting \eqref{eq:system}
first determines $z$, and then the original equations determine
$u$. For $\alpha=1$ we get
\[
 \|z\|_2\leq 4t(\sqrt\ell+\|b\|_2)\leq h^3,\qquad
 \|u\|_2\leq 4t\big(\|m'+b\|_2+\|F+B+bD\|\,h^3\big)\leq\Lambda^3 .
\]
Denote this success event by $\mathcal E$.

Take an independent row $C$ of $r$ untruncated copies of
$\xi_s$. It remains to show that
\begin{equation}\label{eq:test}
   \E[\one_{\mathcal E}p_s(u)]
          =\Prob(\mathcal E,\ Cu=0)\leq n^{-1-\eta+o(1)} .
\end{equation}
Indeed, Markov's inequality will then finish the proof. The
probability of $C=0$ is at most $(O(1)/\sqrt s)^r$, which
already has the desired bound. Fix $C\ne0$ and fix the prices,
leaving $A,B,b$ random. Use $x_0$ in place of $\alpha$. If
$Cu=0$ on $\mathcal E$, the matrix
\[
            \begin{pmatrix}
              A& F'+B &m'+b\\
              C&0&0
            \end{pmatrix},\qquad F'=F-m'D ,
\]
is singular. Its entries are integers, by the forward solution
of \eqref{eq:low}. The advantage of this change is that the
entries in the first $t$ rows are independent translates.

By a left null vector there is a unit vector $v\in\R^t$ such that
\begin{equation}\label{eq:null}
       v^t A\in\R C,\qquad v^t(F'+B)=0,\qquad v^t(m'+b)=0 .
\end{equation}
Moreover we may take $v$ parallel to an integer vector of
length at most $h^{O_k(t)}=n^{O_k(1)}$. Indeed, eliminate the
proportionality factor using a nonzero entry of $C$ and take
minors of a maximal independent set of equations, whose entries
are bounded by $h^{O_k(1)}$. Here $|C_i|\leq s$.

We include the short argument for estimating the probability
of \eqref{eq:null}. It is a version of the least common
denominator argument of Rudelson and Vershynin \cite{RV}.
For a unit vector $v$ put
\[
   D_v=\min\{x\geq 1/2:\dist(xv,\Z^t)\leq L/\sqrt s\},
\]
with value infinity if the set is empty. If $D_v\geq R$,
$1/2\leq R\leq n^{O_k(1)}$, and $Z$ is a column of independent
translated copies of $\xi_s$, then for $\delta\geq 2/R$,
\begin{equation}\label{eq:fourier}
       \sup_y\Prob(|v^t Z-y|\leq\delta)=O(\delta/\sqrt s).
\end{equation}
To see this, integrate the characteristic function, in the
convention $e^{2\pi i x}$, against the triangular function
$(1-2\delta|x|)_+$. Its Fourier transform
\[
            \frac1{2\delta}
             \left(\frac{\sin(\pi y/(2\delta))}{\pi y/(2\delta)}\right)^2
\]
is bounded below by $c/\delta$ on $[-\delta,\delta]$. The
probability is thus bounded by a constant times
\[
  \delta\int_{|x|\leq 1/(2\delta)}
       \prod_i|\cos(\pi xv_i)|^{2s}\,dx
   \leq \delta\int_{|x|\leq 1/(2\delta)}
             e^{-cs\,\dist(xv,\Z^t)^2}\,dx .
\]
The distance is $|x|$ up to $1/2$, and the remaining integrand
is at most $e^{-cL^2}$. This proves \eqref{eq:fourier}, which
also holds after truncation by conditioning.

Group the possible $v$ according to $R\leq D_v<2R$ for dyadic
$R$. There are $O_k(L)$ groups. In each group put
$\rho=L/(R\sqrt s)$. Every $v$ is within $2\rho$ of the
direction of a nonzero integer point of length at most $3R$.
Keeping one representative \emph{in the group} for each such
point gives at most $(O(R))^t$ representatives within distance
$4\rho$ of all the vectors.

Expose the column of $A$ corresponding to a largest entry of
$C$ in absolute value. For a fixed representative, the scalar
products with the other $r-1$ columns of $A$ are now prescribed
to within $O(tq\rho)$, since the ratios of the entries of $C$
to the chosen one have absolute value at most one. For the
remaining $\ell+1$ columns the tolerance is $h^{O_k(1)}\rho$.
Using \eqref{eq:fourier} independently, enlarging the tolerances
to at least $2/R$ if needed, gives the bound
\[
        (O(R))^t\,\big(O(L^2\rho)\big)^{r-1}
                           \big(h^{O_k(1)}\rho\big)^{\ell+1}
                    \leq n^{-1-\eta+o(1)}
\]
for each group. Indeed $R\rho=L/\sqrt s$ and
$t\log L+(\ell+1)\log h=o(L)$. Summing proves \eqref{eq:test}.
\end{proof}

\section{Different ways of writing the same integer}\label{sec:high}

Fix a solution as in Lemma~\ref{lem:random}. We still have
$kN-1$ degrees of freedom. There are two ways to vary a binary
expansion without changing its value. We can exchange two copies
of the same power of two, or we can replace one copy of $2^{j+1}$
by two copies of $2^j$. Accordingly, we use the coordinates
\[
  y_{j,a}=w_{j,a}-x_j,\quad a\in[k],\qquad
  \lambda_j=2x_j-x_{j+1},\quad j<Q.
\]
Here and throughout this section $I\leq j\leq Q$ and $y_{j,1}=0$.
Since $x_I$ is fixed, the $(k-1)N$ differences and $N-1$
carries determine the high weights.

Let us first explain how one grid can give us a choice of about
$(d+1)V$ equations. Suppose we have two choices on just one column.
Separate the two copies of this column and triangulate the larger
grid. Every maximal simplex gives a tree. Identifying the two
columns produces a cycle and, therefore, an equation. The number
of simplices is $\binom{d+1}{a}$ if there are $a+1$ rows. Summing
over the $b+1$ possible columns gives exactly $(d+1)V$. Our task
is to arrange that we can choose \emph{which} column to separate,
and that the resulting equations on different grids can be solved
simultaneously.

Here is the smallest example in which we get a quadrilateral.
The signs on the staircase on the left give the alternating
sum on the cycle on the right, upon identifying $j^-$ and $j^+$.
\[
 \begin{array}{c|ccc}
     & j^- & j' & j^+ \\ \hline
   1 & + & - &   \\
   2 &   & + & -
 \end{array}
 \qquad\longmapsto\qquad
 \begin{array}{c|cc}
     & j & j' \\ \hline
   1 & + & - \\
   2 & - & +
 \end{array}
\]

\subsection{The labels on the remaining blocks}

In each block of the second kind and at each level, partition the
$k$ copies uniformly into a red and a blue set of size $k/2$ each,
independently. Put $K=\lfloor k^{2/3}\rfloor$. At every retained
vertex allow all choices of subsets $S_j^R,S_j^B$ on the respective
sides of sizes
\begin{equation}\label{eq:sizes}
      |S_j^R|=k/4+a_j,\qquad
      |S_j^B|=k/4+b_j+2s_j-s_{j-1},
\end{equation}
where the $s_j$ are integers of absolute value at most $K+1$
and $s_{I-1}=s_Q=0$. These sizes lie strictly between zero and
$k/2$ for large $k$. The selected copies determine the $s_j$,
and \eqref{eq:binary} holds by telescoping. The copies alone
contribute to the score, up to a row and a column function,
\[
               \sum_j\sum_{a\in S_j^R\cup S_j^B} y_{j,a}
                               +\sum_{j<Q}s_j\lambda_j .
\]
We use the low levels to add three terms to this expression.

Give each block an independent uniform index in $[h]$. The
\emph{type} $\theta$ of a row or column consists of this index,
its color and its color rank modulo $M$. Number the $2Mh$ types
by $p_\theta\in[2Mh]$. At a vertex write $\theta_R,\theta_B$
for its two types.

\begin{enumerate}[(i)]
\item To choose where to exchange copies, fix integers
$c_{\theta,a}\in[0,\Lambda]$ such that
\begin{equation}\label{eq:generic}
        \sum_{(a,a')\text{ on the cycle}}
                          (c_{\theta,a}-c_{\theta,a'})\ne0
\end{equation}
on every oriented simple cycle on $[k]$ whose edges are marked
by at least two different types. We allow a cycle of two parallel
edges. Such integers exist. Each condition excludes the zero
set of a nonzero linear form, as is seen at a vertex where
the type changes. There are at most $k(2Mhk)^k<\Lambda$ conditions,
so uniform independent integers work with positive probability.

\item To choose where to carry, put $D_0=2Mh+1$ and define
integer functions by
\[
        R_\theta(0)=0,\qquad
        R_\theta(s+1)-R_\theta(s)=D_0s+p_\theta.
\]
The consecutive differences are strictly increasing, and
different types have disjoint sets of differences.

\item To triangulate the larger grid we will use a product of
two integers $i',j'$. Independently for each block, side, color
rank and complete choice of subsets on that side, draw a uniform
integer $\omega\in[h]$. Order the tuples
\[
      \left(\omega,\ \text{rank modulo }M,\
             \sum_j |S_j^X|,\ \sum_j\sum_{a\in S_j^X}a\right),
                  \qquad X=R,B,
\]
lexicographically, using the full ranges of the four entries.
Let $i',j'$ be the indices of the red and blue tuples in this
list. They are at most $O_k(h^2N^2)\leq h^3$. Different rows have
different indices, as do different columns. On the same row or
column the last two entries distinguish two choices differing
by one exchange or one unit carry. Indeed the former changes
the sum of indices and the latter changes the total size by one
by \eqref{eq:sizes}.
\end{enumerate}

For each choice include in its label the low digits, using
$x_0,\ldots,x_{I-1}$, of the integer
\[
  \Lambda^{10}
     +\Lambda^6\sum_{X=R,B}\sum_j\sum_{a\in S_j^X}c_{\theta_X,a}
     -\Lambda^8\sum_{j<Q} R_{\theta_B}(s_j)
     +2\Lambda^4 i'j' .
\]
This lies in $[0,2^I)$ since $|R_\theta(s_j)|=O_k(h^2)$
and $N=O(L)$. Finally, on the $r$ positions of $u$ include a
uniform binary vector, independently for every vertex and choice.
This completes the description of the polytope.

By \eqref{eq:back}, up to additive row and column terms, the
actual scores are
\begin{equation}\label{eq:scores}
 \underbrace{\sum_{X=R,B}\sum_j\sum_{a\in S_j^X}
      (y_{j,a}+\Lambda^6 c_{\theta_X,a})
    +\sum_{j<Q}\big(s_j\lambda_j-\Lambda^8 R_{\theta_B}(s_j)\big)}
           _{\text{preliminary score}}
    +2\Lambda^4 i'j'+e ,
\end{equation}
where $|e|=O(Ih^3+r\Lambda^3)=o(\Lambda^4)$. Here $e$ depends
on the label and the fixed solution of the first equations
only. In the preliminary score the red and blue choices can be
maximized separately. We will do so first, since the last two
terms together have absolute value $o(\Lambda^5/h)$.

\subsection{Choosing the equations}

Choose $kN-1$ distinct blocks of the second kind with distinct
indices. For each $j<Q$ choose one of them for a carry, designate
a column of type $\theta_j$ in it and choose an integer
$e_j\in[-K,K]$. Put $e_{I-1}=e_Q=0$. For each level $j$ use
a set of $k-1$ of the other chosen blocks for exchanges,
designating a row or a column in each. We call either one a line.
All the chosen blocks are used once.

Start with $\lambda_j^0=\Lambda^8(D_0 e_j+p_{\theta_j})$.
By the consecutive differences of $R_\theta$, the carry term
at a blue type $\theta$ is maximized at
\[
       s_j=e_j+\one_{\{p_\theta<p_{\theta_j}\}},
\]
with both $e_j$ and $e_j+1$ possible at $\theta_j$. All
discarded choices lose at least $\Lambda^8$. In particular
on every designated exchange line the sizes are now fixed.
At level $j$ they are $k/4+a_j$ on the red side and
$k/4+2e_j-e_{j-1}+\xi$ on the blue side, with $|\xi|\leq3$.

In each of the $k-1$ designated exchange lines of level $j$,
we ask that two subsets maximize the sum of the adjusted values
$y_{j,a}+\Lambda^6c_{\theta,a}$ at the required size. To do so
two copies must be tied at the cutoff. Join them by an edge on
$[k]$. One edge for each line gives a tree, since the types
are distinct and \eqref{eq:generic} forbids a cycle. Thus
$y_{j,1}=0$ determines all the $y_{j,a}$ by these ties. They
are multiples of $\Lambda^6$ of absolute value at most
$k\Lambda^7$. At this level there is no further equality of
adjusted values at any type, except a repetition of the same
edge at the same type. Indeed, an additional edge together
with the tree path would contradict \eqref{eq:generic}.
In particular each designated exchange has exactly two
maximizers. We count all solutions of this problem in the next
section.

In a designated carry column the two allowed patterns of
carries each have unique maximizing subsets, as its type is
absent from all exchange trees. Adjust $\lambda_j^0$ to make
their preliminary scores equal. The coefficient of $\lambda_j$
in the difference is one and no other carry variable occurs.
This adjustment is $O_k(\Lambda^7)$, since only sizes at $j$
and $j+1$ change.

Consequently, in each selected block just the designated line
has two competing choices. In any unselected block \emph{at most}
one line can have two competitors. Indeed its index can repeat
only one selected index, and its type can then repeat only at
one line in the grid. At such a repetition we keep both possible
patterns for a carry, or both subsets for an exchange if the
tied pair straddles the cutoff. These lists remain sufficient
when all high differences and carries change by $O_k(\Lambda^5)$.
The original carry gap $\Lambda^8$ dominates the combined
$O_k(N\Lambda^7)$ changes, and the gap in any strict comparison
of adjusted values is at least $\Lambda^6$, dominating the
remaining $O_k(N\Lambda^5)$ changes and the last terms of
\eqref{eq:scores}.

\subsection{Separating a line into two copies}

Suppose the line with two competitors is a column. The case
of a row is identical. Subtract the preliminary row scores and
the first preliminary score on each column. The heights left
are $2\Lambda^4 i'j'+e$ plus the difference $\delta$ of the
two preliminary scores on the second copy of the designated
column only.

Separate the copies and order the enlarged grid by $i',j'$.
The rectangle inequality \eqref{eq:rectangle} is strict,
since $2\Lambda^4$ exceeds four times the largest error.
Thus we have all the staircase paths, independently of $\delta$
and of the random binary vectors on $u$. Each path gives a
unique value of $\delta$ for which its two column potentials
agree. Indeed, varying $\delta$ simply translates the second
potential. At zero their difference has size $O(\Lambda^5)$
by interpolation along the tree. At equality the majorant
descends to the original grid, where the path has one cycle.
Conversely a cell with a cycle must come from such a path.
Before identification its tight entries form a chain, and
to contain a cycle after identification there must be at least
$d+2$ entries. This is the size of a maximal chain.

We keep paths for which the cycle has length at least $2s$.
The expected proportion of these paths is $1-o(1)$, uniformly
in the earlier choices. Indeed the two independent values of
$\omega$ differ by at least $h^{3/4}$ with probability $1-o(1)$.
Conditional on these values at least $c h^{3/4}$ other columns
lie between the two copies with probability $1-o(1)$, by the
binomial tail bound. In a uniform staircase the numbers of
row steps in its columns form a uniform weak composition of
$a$ into $b+2$ parts. Following the path in the tree between
the two copies shows that half the cycle length is one plus
the number of intervening columns with positive parts. Each
part is positive with probability $a/(d+1)$, and two are
positive with probability $a(a-1)/((d+1)d)$. Thus the variance
of the count is at most its mean, and the assertion follows
by Chebyshev's inequality since $s=o(h^{3/4})$.

Choose one such path in each selected block. Solve for the
required differences $\delta$, first along the exchange trees
and then for the carries individually. The corrections are
$O_k(\Lambda^5)$ since the trees have $k$ vertices and each
carry changes only two sizes. In particular
\begin{equation}\label{eq:bounds}
                     |y_{j,a}|,\ |\lambda_j|\leq\Lambda^9.
\end{equation}
The equations just solved are precisely the alternating sums
of labels around the selected cycles. Their coefficient matrix
in the $kN-1$ free variables is invertible by the order in
which we solved them.

Why did we ask for long cycles? In an unselected block with
a competing line fix a candidate path. Its equation prescribes
the value of a nonzero linear form in the high variables, since
its two choices differ by an exchange or a unit carry. Hence
it has a nonzero coefficient on at least one of the selected
right-hand sides. Condition on all other right-hand sides,
the data determining the paths, and all random vectors in the
unselected block. The random part of that one right-hand side
is an alternating sum of $2l$ independent uniform binary vectors
paired with $u$, where $l\geq s$. Its largest atom is therefore
$p_l(u)\leq p_s(u)\leq n^{-1-\eta/2}$.

There are at most $(d+1)V$ paths to test per unselected block,
each costing at most $h$ in normalized volume. If there is no
competing line, every cell is a tree by \eqref{eq:rectangle}.
As in the proof of \eqref{eq:firstcount}, the expected total
fraction lost is $O(nh^2 n^{-1-\eta/2})=o(1)$. Thus in expectation
we can use at least $(1-o(1))\prod V$ choices of trees over all
the unselected blocks of the second kind.

\section{Counting the facets}\label{sec:count}

We have postponed one question. At a given level, in how many
ways can we simultaneously make the required exchanges? A priori
there might be none. For instance, if all the designated lines
are red and the red sets of copies happen to be the same, then
the edges cannot form a spanning tree. The following interpretation
will allow us to do the averaging before computing any volumes.

\subsection{Mixed volumes of hypersimplices}

For $A\subseteq[k]$ let $\Delta(A,l)$ denote the convex hull of
the indicator vectors of the $l$-subsets of $A$. Put $v=k-1$.
On a hyperplane of constant coordinate sum we measure volume
by dropping the last coordinate. For polytopes in such hyperplanes
put
\[
 [P_1,\ldots,P_v]=[t_1\cdots t_v]\,
                    \vol_v(t_1P_1+\cdots+t_vP_v),
\]
where the sum on the right is a Minkowski sum.

We recall why this volume is a homogeneous polynomial with
nonnegative coefficients, for any number of summands. Lift
the vertices of each summand to generic heights and add the
scaled lifted polytopes. The upper faces project to a subdivision
into sums of scaled faces, independent of the positive scales,
since the same linear functional is maximized in each summand.
Within each maximizing set take the differences from one of
its vertices to the others. All these differences together
are linearly independent after projection. Indeed, any prescribed
dependence would impose a nontrivial equation on the heights,
and there are only finitely many sets to consider. Each full
cell is thus an affine image of a product of simplices and its
volume is a monomial. Adding proves the assertion. It follows
by substitution that the bracket is symmetric and multilinear
for Minkowski addition, with
\[
                       [P,\ldots,P]=v!\vol_v(P).
\]

\begin{lemma}\label{lem:mixed}
Fix the carry data and the $v$ designated exchange lines at
one level. Let $P_i=\Delta(A_i,l_i)$, where $A_i$ is the set
of copies available on line $i$ and $l_i$ is its prescribed
size. The number of simultaneous solutions for the exchanges
at this level is $[P_1,\ldots,P_v]$.
\end{lemma}
\begin{proof}
Lift $P_i$ by the linear function with coefficients
$\Lambda^6 c_{\theta_i,a}$. The cells of the sum are now
$\sum_i t_i F_i$, where the $F_i$ maximize the adjusted values
for a common vector $y$, normalized by $y_1=0$. A full cell
having some $F_i$ a point contributes nothing to the coefficient,
as its volume is independent of $t_i$. Otherwise there is a tie
at each cutoff. By the tree argument in Section~\ref{sec:high}
each $F_i$ is a segment and the directions of the segments
are the edge vectors of a tree. Their determinant is $\pm1$
by removing leaves, so the cell has volume $t_1\cdots t_v$.
Conversely each solution gives such a cell and its $y$ is
unique. This also covers a sum of dimension less than $v$,
when both counts vanish.
\end{proof}

Recall that separating a column or a row gives, respectively,
\[
           \binom{d+1}{a}=\frac{(d+1)V}{b+1},\qquad
           \binom{d+1}{b}=\frac{(d+1)V}{a+1}
\]
paths. Thus summing over the columns of a carry block gives
$(d+1)V$, with a uniform average over the column in any
subsequent count. In an exchange block we can use either side.
By Lemma~\ref{lem:mixed} and multilinearity, summing over its
lines and averaging over
its random partition gives the same factor $(d+1)V$ and
replaces its argument in the bracket by
\begin{equation}\label{eq:average}
    \overline P=\E\big(\Delta(A_R,l_R)+\Delta(A_B,l_B)\big).
\end{equation}
This is a Minkowski average. Here we choose a uniform row and
a uniform column and use the complementary sets of copies in
a uniform partition. The two averages are \emph{added}, since
we sum over both kinds of lines. The sizes are independent of
the partition, and distinct blocks use independent partitions.

Put $T_*=kN-1$. To sum over assignments of blocks, sample an
ordered list of $T_*$ different blocks of the second kind.
The indices are distinct with probability $1-O(T_*^2/h)=1-o(1)$.
Conditional on this event they form a uniform list without
replacement from $[h]$, independently of the blocks. Fix the
carry blocks, their indices and columns, and the integers $e_j$.
For each level in turn draw $v$ blocks and indices from those
remaining. Divide the corresponding bracket by $v!$ since
the $v$ exchange blocks were unordered.

Given any history, independent draws with replacement at that
level would give expected normalized bracket $\vol_v(P)$,
where $P$ is the average of \eqref{eq:average} over the
remaining blocks and indices. The probability of a repetition
is $o(1)$, uniformly in the history. The normalized bracket is
bounded by a constant depending only on $k$, by evaluating the
volume polynomial at all ones and using containment in $[0,v]^v$.
Consequently the conditional expectation is $\vol_v(P)+o(1)$.
It remains to estimate this one ordinary volume.

\subsection{The cost of a binary digit}

Let $f_k$ be the density of the sum of $k$ independent uniform
random variables on $[-1/2,1/2]$. It is even and nonincreasing
on the positive half-line, by induction using convolution.
Put $t_j=2e_j-e_{j-1}$. In the preceding average the two sizes
satisfy
\[
       |l_R-k/4|\leq1,\qquad |l_B-k/4-t_j|\leq3 .
\]
We claim that, uniformly over all such mixtures,
\begin{equation}\label{eq:slice}
             \vol_v(P)\geq f_k(|t_j|+4)-e^{-c k\log k}.
\end{equation}

Indeed $P$ is contained in the section of $[0,1]^k$ at coordinate
sum $\beta=\E(l_R+l_B)$. By integrating out the last coordinate
this section has volume $f_k(\beta-k/2)$. We show that very little
of it is missing. For every $i$-subset $A$ of $[k]$ put
$N_i=|A\cap A_R|$. Within the sum hyperplane, $P$ is given by
\[
     \sum_{a\in A} z_a\leq
             b_i\coloneqq\E\big(\min(N_i,l_R)+\min(i-N_i,l_B)\big).
\]
To see this, order the coordinates by decreasing coefficients
of a linear functional. In every summand take the first available
positions in this order. The resulting vertex maximizes all
prefix sums simultaneously, so its average does too. The
functional is a nonnegative combination of these sums up to
a multiple of the total sum.

For $i\leq k/8$ or $i\geq7k/8$ we have $b_i=\min(i,\beta)$,
since both sizes are in $[k/8,3k/8]$. For every $i$ we have
$\min(i,\beta)-b_i=O(k^{2/3})$. Indeed $N_i$ has mean $i/2$
and variance at most $k/4$ by negative correlation. Replacing
it by its mean and the two sizes by $k/4$ costs $O(k^{2/3})$
and gives $\min(i,k/2)$.

A point in the section violating one of these inequalities
must therefore satisfy either
\[
           \sum_{a\in A}(1-z_a)\leq Ck^{2/3}
            \qquad\text{or}\qquad
           \sum_{a\notin A}z_a\leq Ck^{2/3},
\]
according as $i\leq\beta$ or $i>\beta$. At least $k/8$
coordinates are involved. If there are $m'$ of them, drop
a coordinate outside this set. By the simplex volume formula
the volume in question is at most $(Ck^{2/3})^{m'}/m'!$.
Even after summing over all subsets this gives the error in
\eqref{eq:slice}.

We can now see why the cost per binary digit is close to two.
Uniformly for integers $|x|\leq K$,
\begin{equation}\label{eq:half}
              \sum_{y=-K}^K f_k(|2y-x|+4)
                         \geq \frac12-o_k(1),
\end{equation}
where $o_k(1)$ tends to zero as $k$ tends to infinity. In fact
the sum of $f_k$ on a lattice of spacing two differs from
half its integral by at most $2f_k(0)$ by monotonicity on
the two half-lines. Shifting out by four omits at most four
more terms. Also $f_k(0)=O(k^{-1/2})$. To see this, express
each of the first $k-1$ uniforms as the sum of a uniform on
$[-1/4,1/4]$ and an independent fair choice of $\pm1/4$.
An interval of length one contains at most three points of the
resulting binomial lattice. Finally the terms omitted by the
cutoff $K$ are probabilities for the sum of the first $k-1$
uniforms in disjoint intervals of length one outside
$[-K+1,K-1]$, with multiplicity at most two. Their sum is
$O(k/K^2)$ by Chebyshev's inequality.

For the last level $e_Q=0$ is prescribed. Here the right side
of \eqref{eq:slice} is bounded below by a positive constant
depending only on $k$ for large $k$. Indeed the central section
has volume at least $1/k$ by unimodality. Contracting it towards
a vertex with all coordinates equal gives
\[
         f_k(w)\geq (1-2|w|/k)^{k-1}/k,\qquad |w|\leq K+4 .
\]
This dominates the error in \eqref{eq:slice}.

\subsection{Putting everything together}

For fixed carries we can multiply the uniform lower bounds
\eqref{eq:slice}, with the $o(1)$ errors from sampling, by
conditioning backwards over the levels. We may replace negative
bounds by zero. Now sum over $e_{Q-1},\ldots,e_I$ in this order,
using \eqref{eq:half} at every free step. For each sufficiently
large fixed $k$ and then all sufficiently large $n$, the sum of
the expected products of normalized brackets is at least
\[
                         c_k(1/2-\delta_k)^N,
            \qquad c_k>0,\quad\lim_{k\to\infty}\delta_k=0 .
\]
Indeed the volume and sampling errors cost at most
$(2K+1)(e^{-ck\log k}+o(1))$ at each free step.

There are $B_*=(1+o(1))n/(d+1)$ blocks of the second kind.
The fractions of long paths in the selected blocks are
independent conditional on the preliminary choices. Our
estimate for the unselected blocks applies to every such
selection. Thus, dividing by the product of the $V$'s as
in \eqref{eq:firstcount}, the expected contribution of the
second kind of blocks is at least
\begin{align*}
 &B_*(B_*-1)\cdots(B_*-T_*+1)\,(d+1)^{T_*}
                  (1-o(1))^{T_*} c_k(1/2-\delta_k)^N\\
 &\hspace{35mm}\geq n^{T_*-3/2-\epsilon_k-o(1)},
                      \qquad \lim_{k\to\infty}\epsilon_k=0.
\end{align*}
Here we used $T_*=O_k(\log n)$ and $N\sim(3/2)\log_2 n$.

Let us verify that we have counted distinct facets. Put
$\gamma=x_Q/2^Q$. Solving the carry recurrence backwards
in \eqref{eq:bounds} gives $w_{j,a}=\gamma 2^j+O(\Lambda^9)$
on the high levels, with $|\gamma-1|=O(\Lambda^9/2^I)$ since
$x_I=2^I$. By \eqref{eq:binary} every label has score
\[
       \gamma\left(F+2W+\frac k2\sum_{j=I}^Q 2^j\right)
                    +O\big(2^I+p\Lambda^9\big).
\]
This includes the possible extra use of $x_I$ in \eqref{eq:low}.
The error is $o(\sqrt U)$, so Lemma~\ref{lem:glue} gives the
desired majorant. The selected cycles give $p-1$ independent
equations by \eqref{eq:system} and the successive solution of
the exchange and carry equations after fixing $x_I$. Hence
\eqref{eq:dependence} gives a facet.

Conversely, normalize its outer normal by $x_I=2^I$. We recover
the heights and the majorant, hence the order and all tight
cells by Lemma~\ref{lem:glue}. The selected blocks are exactly
those with a cycle. On blocks of the first kind the tight entries
recover the simplex of $Z$. On a selected block of the second
kind the label records the two subsets at every level, and
thus all the carries. Only one line uses two different choices
on its side. Comparing them recovers the exchanged pair and
its level, or the carry and its level, with $e_j$ the smaller
carry. This recovers the exchange trees, their solutions and
the separated paths. Thus for a fixed realization of all the
random choices no facet is counted twice.

Finally, the count for the blocks of the second kind holds
uniformly for every successful choice in the blocks of the first
kind. We can therefore multiply it by \eqref{eq:firstcount}.
Since $t+T_*=p-1$, this gives \eqref{eq:objective} as soon
as $\eta+\epsilon_k<\varepsilon$ and $n$ is sufficiently large.
Summing over the orders in Lemma~\ref{lem:orders} and using
$m!\geq n!/n^p$, we obtain at least
\[
      \frac{m!}{2}\, n^{t-1-\eta-o(1)}
                       n^{T_*-3/2-\epsilon_k-o(1)}
          \geq \frac{n!}{2}\,n^{-7/2-\eta-\epsilon_k-o(1)}
\]
facets in expectation. Some realization has at least this many
facets. This completes the proof of Theorem~\ref{thm:main}.

\newpage
\section{Final remarks}

Theorem~\ref{thm:main} shows that the limit in
\cite[Conjecture~5.1]{CF} exists and is zero. On the other hand,
we do not know the answer to the following question.

\begin{question}
Does the limit
\[
             \lim_{n\to\infty}\frac{\log(n!)-\log g(n)}{\log n}
\]
exist? If so, is it equal to $3$?
\end{question}

The value $3$ would mean that $g(n)=(n-3)!\,n^{o(1)}$.
Even deciding whether $g(n)>(n-3)!$ for all sufficiently large
$n$ seems to be an interesting problem.

\end{document}